\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{graphicx,booktabs,array,longtable}
\usepackage{tikz}\usetikzlibrary{arrows.meta}
\usepackage{tocloft}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{22,76,128}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
 pdftitle={Entropy derivatives alternate for every mixture of two Gaussians},
 pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\n}{\mathsf n}
\newcommand{\ob}{\mathsf o}
\newcommand{\NN}{\mathcal N}

\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\erf}{erf}
\DeclareMathOperator{\erfcx}{erfcx}
\DeclareMathOperator{\Daw}{Daw}
\DeclareMathOperator{\Exc}{Exc}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\title{\vspace{-2.7em}Entropy derivatives alternate\\ for every mixture of two Gaussians\\[3pt]
\large On the line for all parameters, about a common centre exactly up to dimension four}
\author{Eren Ercan\\\small\href{mailto:eren321@gmail.com}{eren321@gmail.com}}
\date{\small 23 December 2026\vspace{-1.25em}}
\begin{document}
\maketitle
\begin{abstract}
Let $h(t)$ be the entropy of $X+\sqrt t\,Z$, where $Z$ is an independent standard Gaussian. The signs of $h',h'',h''',\dots$ were conjectured to alternate for every $X$, and this is known to be false. We prove that they alternate for every mixture of two Gaussians on the line, for all weights, means and variances. The Fisher information of such a mixture along the heat flow is the Laplace transform of a positive function, for which we give a formula.

Two components and dimension four are the limits of this behaviour. In $\R^d$ let two Gaussians with covariances $v_1I$ and $v_2I$ have the same centre. Then the signs alternate for all weights and variances if and only if $d\le4$. For $d\ge5$ they fail to alternate as soon as the weight $p$ of the wider Gaussian satisfies
\[
 \frac p{1-p}>\Bigl(\cos\frac{2\pi}d\Bigr)^{-d/2},
\]
and for every fixed $p$ they fail to alternate in all sufficiently high dimensions. On the line, a third Gaussian of arbitrarily small weight can destroy the alternation.
\end{abstract}

{\small\setlength{\parskip}{0pt}\renewcommand{\cftsecfont}{\normalfont\small}\renewcommand{\cftsecpagefont}{\normalfont\small}\tableofcontents}
\clearpage

\section*{Table of results}
\addcontentsline{toc}{section}{Table of results}
\renewcommand{\arraystretch}{1.15}
{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}@{}}
\toprule
Law of $X$, with $p+q=1$ & Conclusion & Statement and proof\\
\midrule
\endfirsthead
\toprule
Law of $X$, with $p+q=1$ & Conclusion & Statement and proof\\
\midrule
\endhead
$q\,N(x_1,v_1)+p\,N(x_2,v_2)$ on the line, any parameters & All derivatives of the entropy alternate in sign, and $0<(-1)^{n-1}h^{(n)}(t)\le\frac12\ee^{1-n}n^n\,t^{-n}$ & \hyperref[thm:line]{Theorem \ref*{thm:line}}; \hyperref[sec:line]{proof}\\
The same law & Formula for the positive function whose Laplace transform is the Fisher information & \hyperref[prop:gamma]{Proposition \ref*{prop:gamma}}\\
$q\,N(0,v_1I)+p\,N(0,v_2I)$ in $\R^d$, $d\le4$ & All derivatives of the entropy alternate in sign & \hyperref[thm:dim]{Theorem \ref*{thm:dim}(a)}; \hyperref[sec:centre]{proof}\\
The same law, $d\ge5$, $v_1<v_2$ & Some derivative has the wrong sign if $\frac pq>(\cos\frac{2\pi}d)^{-d/2}$, that is $p>0.9496$ for $d=5$, $p>\frac89$ for $d=6$, $p>\frac45$ for $d=8$ & \hyperref[thm:dim]{Theorem \ref*{thm:dim}(b)}; \hyperref[sec:five]{proof}\\
The same law, $v_1<v_2$, any fixed $p\in(0,1)$ & Some derivative has the wrong sign in every dimension $d\ge d_0(p)$ & \hyperref[thm:dim]{Theorem \ref*{thm:dim}(c)}; \hyperref[sec:high]{proof}\\
$10^{-6}N(0,I)$ ${}+(1-10^{-6})\,N(0,8I)$ in $\R^{20}$ & The seventh derivative of the entropy is negative at $t=0$ & \hyperref[prop:twenty]{Proposition \ref*{prop:twenty}}\\
$q\,N(0,v_1)+p\,N(0,v_2)$ on the line with $v_1<v_2$ and $q>p$, plus a third Gaussian of arbitrarily small weight & Some derivative has the wrong sign for a suitable third variance & \hyperref[thm:third]{Theorem \ref*{thm:third}}; \hyperref[sec:third]{proof}\\
$N(0,1)$, $N(0,2)$, $N(0,100)$ with weights $1-10^{-4}-10^{-8}$, $10^{-4}$, $10^{-8}$ & The fortieth derivative of the entropy is positive at $t=\frac3{10}$ & \hyperref[prop:forty]{Proposition \ref*{prop:forty}}\\
\bottomrule
\end{longtable}}\addtocounter{table}{-1}

\begin{figure}[p]
\centering
\input{fig_flagship.tex}
\caption{Two Gaussians with a common centre in $\R^d$. Top: the numbers $a_k(t)=\frac{t^{k+1}}{k!}(-1)^kJ^{(k)}(t)/(qd)$ for variances $0$ and $1$ and weights $\frac qp=\ee^{-8}$, as functions of the order $k$ and the time $t$. Alternating signs mean that no red appears. In $\R^4$ every value is positive. In $\R^8$ the same weights and variances produce a fan of wrong signs. Bottom left: the weights $p$ of the wider Gaussian for which some derivative has the wrong sign. Above the solid curve $\frac pq=(\cos\frac{2\pi}d)^{-d/2}$ this is Theorem~\ref{thm:dim}. From about $d=98$ on the boundary is lower and was found numerically (dashed). Below the boundary the function $f$ with $J(t)=\int\ee^{-ts}f(s)\dd s$ was positive at all points where it was computed. Bottom right: the first $n$ for which $h^{(n)}$ can have the wrong sign, over all weights, variances and times (numerical, Section~\ref{sec:first}).}
\label{fig:flagship}
\end{figure}

\section{Introduction}\label{sec:intro}

Let $X$ be a random vector in $\R^d$, let $Z\sim N(0,I_d)$ be independent of $X$, and let $p_t$ be the density of $X+\sqrt t\,Z$ for $t>0$. Put
\[
 h(t)=-\int p_t\log p_t,\qquad J(t)=\int\frac{|\nabla p_t|^2}{p_t},\qquad h'(t)=\tfrac12J(t).
\]
For every $X$ we have $h'>0$ and $h''<0$ \cite{McKean,Costa}. Cheng and Geng \cite{CG} conjectured that
\begin{equation}\label{CM}\tag{CM}
 (-1)^{n-1}h^{(n)}(t)\ge0\qquad(n\ge1,\ t>0),
\end{equation}
which says that $J$ is \emph{completely monotone}. They proved it on the line for $n\le4$. For $n=3$ it holds in dimensions $d\le4$ \cite{GYG}, and for log-concave laws it holds for $n\le5$ in every dimension \cite{WangOtto}. In general \eqref{CM} is false. Gu and Sellke \cite{GS} found a law on the line that violates it at $n=5$, and planar and log-concave examples followed \cite{ZFGWhex,ZFGWlog}. Three atoms on a line violate it for all positions and weights \cite{E}. In dimension $41$ it fails at $n=3$ \cite{Kit,Ful}.

None of these laws is a mixture of two Gaussians. We determine what happens for such mixtures.

\begin{theorem}[Two Gaussians on the line]\label{thm:line}
Let $X$ have the law $q\,N(x_1,v_1)+p\,N(x_2,v_2)$ with $x_1,x_2\in\R$, $v_1,v_2\ge0$, $p,q>0$ and $p+q=1$. Then $J$ is completely monotone, and
\begin{equation}\label{size}
 0<(-1)^{n-1}h^{(n)}(t)\le\frac{\ee^{1-n}n^n}{2\,t^n}\qquad(n\ge1,\ t>0).
\end{equation}
If $v_1<v_2$, then $J(t)=\int_0^\infty\ee^{-ts}f(s)\dd s$ with a continuous function $f>0$.
\end{theorem}

The function $f$ is a double integral of elementary functions (Proposition~\ref{prop:gamma}). In $\R^d$ the theorem also gives \eqref{CM} for $q\,N(x_1,\Sigma_1)+p\,N(x_2,\Sigma_2)$ when $\Sigma_2-\Sigma_1$ is a multiple of $uu^{\mathsf T}$ and $x_2-x_1$ is a multiple of $u$ for an eigenvector $u$ of $\Sigma_1$. The component along $u$ is then independent of the orthogonal component, which is Gaussian, and their Fisher informations add.

\begin{theorem}[Common centre]\label{thm:dim}
Let $X$ have the law $q\,N(0,v_1I)+p\,N(0,v_2I)$ in $\R^d$, with $0\le v_1<v_2$, $p,q>0$ and $p+q=1$.
\begin{enumerate}[label=(\alph*),nosep]
\item If $d\le4$, then $J$ is completely monotone.
\item If $d\ge5$ and $\dfrac pq>\Bigl(\cos\dfrac{2\pi}d\Bigr)^{-d/2}$, then $J$ is not completely monotone.
\item For every $p\in(0,1)$ there is $d_0(p)$ such that $J$ is not completely monotone for any $d\ge d_0(p)$.
\end{enumerate}
\end{theorem}

The condition in (b) and the bound $d_0(p)$ do not involve the variances. Together, (a) and (b) say that all mixtures of two centred isotropic Gaussians in $\R^d$ satisfy \eqref{CM} if and only if $d\le4$. Figure~\ref{fig:flagship} compares $\R^4$ with $\R^8$ and shows the weights and orders at which the signs fail.

\begin{theorem}[A third Gaussian]\label{thm:third}
Let $0\le v_1<v_2$, $q>p>0$ and $p+q=1$. For every $\eta>0$ there are $w\in(0,\eta)$ and $V>v_2$ such that the law
\[
 (1-w)\bigl(q\,N(0,v_1)+p\,N(0,v_2)\bigr)+w\,N(0,V)
\]
on the line violates \eqref{CM} for some $n$ and $t$.
\end{theorem}

\subsection*{Why dimension four}
Let $v_1=0$, $v_2=1$ and $\alpha=\frac d2$. Splitting $J$ according to the likelihood ratio of the two Gaussians (Lemma~\ref{lem:single}) writes it as a positive average of the functions
\[
 (t+1)^{\alpha-2}\cdot\frac1{y(a+py^\alpha)}\Big|_{y=t/(t+1)},\qquad a>0 .
\]
The power $\alpha$ comes from the normalising constants $t^{-d/2}$ and $(t+1)^{-d/2}$. The function $1/(y(1+y^\alpha))$ is the Laplace transform of $1-E_\alpha(-s^\alpha)$ with the Mittag-Leffler function $E_\alpha$. For $\alpha=1$ this is $1-\ee^{-s}$, and for $\alpha=2$ it is $1-\cos s$. For $\alpha\le2$ it is nonnegative. At $\alpha=2$ the oscillation no longer decays, and for $\alpha>2$ it grows. The factor $(t+1)^{\alpha-2}$ changes its monotonicity at the same place. In $\R^4$ two Gaussians with a common centre are therefore exactly at the boundary.

\subsection*{Two centres on the line}
Let $c=|x_1-x_2|/\sqrt{v_2-v_1}$. For $c>0$ the function $f$ contains an oscillating kernel, and the positivity of single terms is lost. We bound the kernel uniformly in $c$. This removes one of the three parameters and leaves two inequalities in the remaining two parameters $m,\ell$ (Proposition~\ref{prop:two}). They are proved by hand outside a compact region and by interval evaluation inside it. Figure~\ref{fig:margin} shows both sides of the argument.

\section{Preliminaries}\label{sec:prelim}

\subsection*{Two components}
Let $X$ have the law $q\,N(x_1,v_1I)+p\,N(x_2,v_2I)$ in $\R^d$ and put $s_i=t+v_i$. With $\varphi_s(y)=(2\pi s)^{-d/2}\ee^{-|y|^2/2s}$ let
\[
 A_1=q\,\varphi_{s_1}(\cdot-x_1),\qquad A_2=p\,\varphi_{s_2}(\cdot-x_2),\qquad \sigma_i=\nabla\log A_i=-\frac{y-x_i}{s_i}.
\]
Then $p_t=A_1+A_2$ and $\dfrac{|A_1\sigma_1+A_2\sigma_2|^2}{A_1+A_2}=A_1|\sigma_1|^2+A_2|\sigma_2|^2-\dfrac{A_1A_2}{A_1+A_2}|\sigma_1-\sigma_2|^2$. Hence
\begin{equation}\label{JG}
 J(t)=d\Bigl(\frac q{s_1}+\frac p{s_2}\Bigr)-G(t),\qquad G(t)=\int\frac{A_1A_2}{A_1+A_2}\,|\sigma_1-\sigma_2|^2\dd y>0 .
\end{equation}

\subsection*{Completely monotone functions}
A function $F$ on $(0,\infty)$ is completely monotone if $(-1)^kF^{(k)}\ge0$ for all $k\ge0$. By Bernstein's theorem this holds if and only if $F(t)=\int_{[0,\infty)}\ee^{-ts}\mu(\!\dd s)$ with a positive measure $\mu$ \cite[Ch.~IV]{Widder}. The formula extends $F$ to an analytic function in $\Real t>0$ with
\begin{equation}\label{maxreal}
 |F(t)|\le F(\Real t)\qquad(\Real t>0).
\end{equation}
Sums, products, positive averages and pointwise limits of completely monotone functions are completely monotone. If $F$ is completely monotone and $\phi>0$ is a Bernstein function, that is, $\phi'$ is completely monotone, then $F\circ\phi$ is completely monotone \cite[Thm.~3.7]{SSV}.

\begin{lemma}\label{lem:continue}
Let $F$ be real analytic on $(0,\infty)$ and completely monotone on $(t_0,\infty)$ for some $t_0>0$. Then $F$ is completely monotone on $(0,\infty)$.
\end{lemma}
\begin{proof}
Let $F(t)=\int\ee^{-ts}\mu(\!\dd s)$ for $t>t_0$ and let $t_1$ be the abscissa of convergence. For a positive measure $t_1$ is a singular point of the analytic function defined by the integral \cite[Thm.~II.5b]{Widder}. This function agrees with $F$ on $(t_1,\infty)$, and $F$ is analytic at every positive point. Hence $t_1\le0$.
\end{proof}

If all variances are increased by the same number $\sigma^2$, then $J(t)$ is replaced by $J(t+\sigma^2)$. If $X$ is multiplied by $r>0$, then $J(t)$ is replaced by $r^{-2}J(t/r^2)$. By Lemma~\ref{lem:continue} neither operation changes whether $J$ is completely monotone. We may therefore assume $v_1=0$ and $v_2=1$ whenever $v_1<v_2$.

\section{A common centre}\label{sec:centre}

Let $x_1=x_2=0$, $v_1=0$, $v_2=1$ and $\alpha=\frac d2$.

\begin{lemma}\label{lem:single}
For $t>0$,
\begin{equation}\label{single}
 J(t)=\frac d{t+1}+\frac{dq}{(t+1)^2}+\frac{2q^2}{\Gamma(\alpha)}\int_0^\infty z^\alpha\ee^{-z(t+2)}\,\frac{(t+1)^{2\alpha-1}}{t\,\bigl(q\ee^{-z}(t+1)^\alpha+p\,t^\alpha\bigr)}\dd z .
\end{equation}
\end{lemma}
\begin{proof}
Here $\sigma_1-\sigma_2=-y/(t(t+1))$, and $\frac{A_1A_2}{A_1+A_2}=A_1-\frac{A_1^2}{A_1+A_2}$. Since $\int A_1|y|^2\dd y=dqt$, the term $A_1$ together with $d(\frac qt+\frac p{t+1})$ contributes
\[
 \frac{dq}t+\frac{dp}{t+1}-\frac{dq}{t(t+1)^2}=\frac d{t+1}+\frac{dq}{(t+1)^2}.
\]
In the remaining term put $z=|y|^2/(2t(t+1))$. Then
\[
 A_1=q(2\pi t)^{-\alpha}\ee^{-z(t+1)},\qquad \frac{A_2}{A_1}=\frac pq\Bigl(\frac t{t+1}\Bigr)^{\alpha}\ee^z,\qquad |y|^2\dd y\ \to\ \frac{\pi^\alpha}{\Gamma(\alpha)}(2t(t+1))^{\alpha+1}z^\alpha\dd z,
\]
and $\int\frac{A_1}{1+A_2/A_1}\frac{|y|^2}{t^2(t+1)^2}\dd y$ is the last term of \eqref{single}.
\end{proof}

\subsection{Dimensions one to four}
\begin{lemma}\label{lem:ML}
For $0<\alpha\le2$ and $a,p>0$ the function $y\mapsto\dfrac1{y(a+py^\alpha)}$ is completely monotone on $(0,\infty)$.
\end{lemma}
\begin{proof}
Replacing $y$ by $(a/p)^{1/\alpha}y$ we may take $a=p=1$. For $b>0$ we have $\int_0^\infty\ee^{-bu}\dd u=\frac1b$ and $\int_0^\infty\ee^{-bu}\cos u\dd u=\frac b{1+b^2}$. With $b=y^{\alpha/2}$,
\begin{equation}\label{cosine}
 \int_0^\infty(1-\cos u)\,y^{\alpha/2-1}\ee^{-uy^{\alpha/2}}\dd u=\frac1y-\frac{y^{\alpha-1}}{1+y^\alpha}=\frac1{y(1+y^\alpha)} .
\end{equation}
For $\alpha\le2$ the function $y^{\alpha/2-1}$ is completely monotone and $y^{\alpha/2}$ is a Bernstein function. So $y^{\alpha/2-1}\ee^{-uy^{\alpha/2}}$ is completely monotone for every $u\ge0$, and $1-\cos u\ge0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dim}(a)]
Let $\phi(t)=\frac t{t+1}=1-\frac1{t+1}$, which is a Bernstein function. For $a=q\ee^{-z}$,
\[
 \frac{(t+1)^{2\alpha-1}}{t\,(a(t+1)^\alpha+pt^\alpha)}=(t+1)^{\alpha-2}\cdot\frac1{\phi\,(a+p\phi^\alpha)} .
\]
If $\alpha\le2$, both factors are completely monotone, the second by Lemma~\ref{lem:ML}. The factor $\ee^{-z(t+2)}$ and the first two terms of \eqref{single} are completely monotone as well.
\end{proof}

\subsection{Dimension five and above}\label{sec:five}
\begin{proof}[Proof of Theorem~\ref{thm:dim}(b)]
Let $\psi=\frac{2\pi}d=\frac\pi\alpha$ and $\rho=(p/q)^{1/\alpha}$. The hypothesis is $\rho\cos\psi>1$, and $0<\psi<\frac\pi2$ because $d\ge5$. The map $\zeta=\frac{t+1}t$ takes $\Real t>0$ onto $\Real\zeta>1$. The arc
\[
 \zeta(\theta)=\rho\,\ee^{\ii\theta},\qquad t(\theta)=\frac1{\zeta(\theta)-1}\qquad(0\le\theta\le\psi)
\]
satisfies $\Real\zeta(\theta)\ge\rho\cos\psi>1$, hence $\Real t(\theta)>0$, and $t(0)=\frac1{\rho-1}>0$. The bracket in \eqref{single} is
\[
 q\ee^{-z}(t+1)^\alpha+p\,t^\alpha=p\,t^\alpha\bigl(1-\ee^{\varpi-z}\bigr),\qquad \varpi=\log\Bigl(\frac qp\,\zeta^\alpha\Bigr)-\ii\pi,
\]
with $\varpi(t(\theta))=\ii(\alpha\theta-\pi)$. For $\theta<\psi$ it has no zero $z\ge0$. So \eqref{single} continues $J$ analytically along the arc up to its end $t_*=t(\psi)$, where $\varpi=0$.

Suppose that $J$ is completely monotone. Then $J$ is analytic in $\Real t>0$, and all its derivatives stay bounded along the arc. Near $(t_*,0)$ the function $\frac1{1-\ee^{\varpi-z}}-\frac1{z-\varpi}$ is analytic in $(t,z)$. Up to functions that are analytic at $t_*$, \eqref{single} therefore equals
\[
 C(t)\int_0^1\frac{z^\alpha}{z-\varpi}\dd z,\qquad C(t)=\frac{2q^2}{p\,\Gamma(\alpha)}\,\frac{(t+1)^{2\alpha-1}}{t^{\alpha+1}}\,\ee^{-\varpi(t+2)}\ne0 .
\]
The integral is a function analytic at $\varpi=0$ plus
\[
 -\frac\pi{\sin\pi\alpha}(-\varpi)^\alpha\quad(\alpha\notin\mathbb Z),\qquad\text{or}\qquad-\varpi^\alpha\log(-\varpi)\quad(\alpha\in\mathbb Z).
\]
Since $\varpi'(t_*)=\alpha\zeta'(t_*)/\zeta(t_*)\ne0$, the derivative of $J$ of order $\lfloor\alpha\rfloor+1$ is unbounded as $t\to t_*$ along the arc. This is a contradiction.
\end{proof}

The bound in (b) is $p>0.9496$ for $d=5$, $p>\frac89$ for $d=6$, $p>\frac45$ for $d=8$ and $p>\frac{64}{91}$ for $d=12$. It tends to $\frac12$ as $d\to\infty$.

\subsection{High dimension}\label{sec:high}
Let $\eta(x)=\dfrac{x(x+1)}{(x+\frac12)^2}=1-\dfrac1{(2x+1)^2}$, an increasing function of $x>0$.

\begin{lemma}\label{lem:shells}
For $x>0$,
\[
 \frac{pq\,d}{(x+p)(x+\frac12)^2}\,\eta(x)^{d/2}\le G(x)\le\frac{\sqrt{pq}\;d}{2x(x+1)(x+\frac12)}\,\eta(x)^{d/4}.
\]
\end{lemma}
\begin{proof}
We have $G(x)=\frac1{x^2(x+1)^2}\int\frac{A_1A_2}{A_1+A_2}|y|^2\dd y$. The function $\sqrt{A_1A_2}$ equals $\sqrt{pq}\,\eta(x)^{d/4}$ times the density of $N(0,\tau I)$ with $\tau=\frac{x(x+1)}{x+1/2}$, so $\int\sqrt{A_1A_2}\,|y|^2\dd y=\sqrt{pq}\,\eta(x)^{d/4}\,d\tau$. The upper bound follows from $\frac{A_1A_2}{A_1+A_2}\le\frac12\sqrt{A_1A_2}$. By the Cauchy--Schwarz inequality
\[
 \Bigl(\int\sqrt{A_1A_2}\,|y|^2\Bigr)^2\le\int\frac{A_1A_2}{A_1+A_2}|y|^2\cdot\int(A_1+A_2)|y|^2,\qquad \int(A_1+A_2)|y|^2=d(x+p),
\]
which gives the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dim}(c)]
Suppose that $J$ is completely monotone in dimension $d$. Since $J(x)\le\frac dx$, \eqref{maxreal} and \eqref{JG} give
\[
 |G(t)|\le\frac{dq}{|t|}+\frac{dp}{|t+1|}+\frac d{\Real t}\le\frac{2d}{\Real t}\qquad(\Real t>0).
\]
Let $H=\{\Real t>\frac1{10}\}$ and $S=[\frac1{10},5]$. Then $|G|\le20d$ on $H$. On $S$ Lemma~\ref{lem:shells} and $\eta(5)=\frac{120}{121}$ give $|G|\le20d\,(\frac{120}{121})^{d/4}$. The map $t\mapsto\sqrt{(t-\frac1{10})^2-(\frac{49}{10})^2}$ takes $H\setminus S$ onto the right half-plane and the two sides of $S$ onto the segment from $-\frac{49}{10}\ii$ to $\frac{49}{10}\ii$. The harmonic measure of $S$ at the point $20$ is therefore
\[
 \omega=\frac2\pi\arctan\frac{4.9}{\sqrt{19.9^2-4.9^2}}=0.15838\ldots
\]
The function $\log|G|$ is subharmonic, so $G(20)\le20d\,(\frac{120}{121})^{\omega d/4}$. On the other hand $\eta(20)=\frac{1680}{1681}$, and Lemma~\ref{lem:shells} gives $G(20)\ge\frac{pq\,d}{21\cdot20.5^2}(\frac{1680}{1681})^{d/2}$. Because
\[
 \tfrac12\log\tfrac{1681}{1680}=0.0002975\ldots<\tfrac\omega4\log\tfrac{121}{120}=0.0003286\ldots,
\]
the two bounds for $G(20)$ contradict each other when $d$ is large.
\end{proof}

The mechanism is general: if $J$ is completely monotone, then $G$ is bounded in a half-plane and cannot be too small on a segment of the real axis compared with its size further out. In high dimension the two Gaussians live on two separate shells until $t$ is of order $\sqrt d$, and $G$ decays like $\exp(-d/(16t^2))$ for smaller $t$. Numerically, equal weights $p=q=\frac12$ first fail at $d=100$ among the even dimensions.

\subsection{The first wrong derivative}\label{sec:first}
\begin{proposition}\label{prop:twenty}
Let $X$ have the law $10^{-6}N(0,I)+(1-10^{-6})N(0,8I)$ in $\R^{20}$. Then
\[
 h^{(7)}(0)=-7.7392047\ldots\cdot10^{-4}<0,
\]
while \eqref{CM} requires $h^{(7)}\ge0$.
\end{proposition}
\begin{proof}
By \eqref{single} the Taylor coefficients of $J$ are single integrals of elementary functions. They are computed in ball arithmetic by \texttt{examples.py} (Appendix~\ref{app:ex}).
\end{proof}

Figure~\ref{fig:flagship} shows the smallest $n$ for which $(-1)^{n-1}h^{(n)}$ is negative for some weights, variances and time. It was found by expanding \eqref{single} in powers of $t-t_0$ in quadruple precision on a grid of weights and times $t_0$. It is $238$ for $d=5$, $73$ for $d=6$, $38$ for $d=7$, $22$ for $d=8$ and $13$ for $d=10$. The minimum $n=7$ is attained for $14\le d\le21$. Beyond that it grows slowly, to $12$ at $d=100$. For $d\le4$ the same computation finds none up to order $60$, in agreement with Theorem~\ref{thm:dim}.

\section{Two Gaussians on the line}\label{sec:line}

Let $v_1<v_2$. Put
\[
 \delta=v_2-v_1,\qquad \bar v=\tfrac12(v_1+v_2),\qquad c=\frac{|x_1-x_2|}{\sqrt\delta},\qquad \lambda=\tfrac12\log\tfrac pq,
\]
and for $s>0$
\[
 S=\tfrac12\delta s,\qquad m=\tfrac14c^2-S,\qquad \ell=\lambda-\tfrac14c^2 .
\]
For $u,w\in\R$ and $-1<\kappa<1$ let
\begin{equation}\label{N}
 N(u;w,\kappa)=\int_{-B}^B\ee^{\frac12\kappa(B^2-r^2)}\cosh\bigl(r\sqrt{-u-w}\,\bigr)\dd r,\qquad B=\sqrt{u-w},
\end{equation}
if $u>w$, and $N(u;w,\kappa)=0$ if $u\le w$. Here $\cosh(r\sqrt{-b})=\cos(r\sqrt b)$ for $b>0$.

\begin{proposition}[Spectral density]\label{prop:gamma}
For large $t$ we have $J(t)=\int_0^\infty\ee^{-ts}f(s)\dd s$, where
\begin{equation}\label{f}
 f(s)=2\sqrt{pq}\;\ee^{-\bar vs}\bigl(\cosh(\ell+m)-\Gamma\bigr)
\end{equation}
and, with $w=h+m$ and $\kappa=\tanh(\ell+h)$,
\begin{equation}\label{Gam}
 \Gamma=\frac1\pi\int_0^\infty\sqrt h\,\sech(\ell+h)\bigl[N(c\sqrt h;w,\kappa)+N(-c\sqrt h;w,\kappa)\bigr]\dd h .
\end{equation}
\end{proposition}

The integral runs over a bounded set, since $c\sqrt h>h+m$ means $(\sqrt h-\frac c2)^2<S$. If $f\ge0$, then $J$ is completely monotone on some interval $(t_0,\infty)$, and by Lemma~\ref{lem:continue} on $(0,\infty)$. So Theorem~\ref{thm:line} for $v_1<v_2$ is the inequality $\Gamma<\cosh(\ell+m)$.

\begin{lemma}\label{lem:bessel}
Let $-1<\kappa<1$, $\sigma>1$ and $\alpha,\tilde\alpha\in\R$. Then
\[
 \frac1{2\pi\ii}\int_{\sigma-\ii\infty}^{\sigma+\ii\infty}\frac{\ee^{\frac12\alpha v+\frac12\tilde\alpha/v}}{\sqrt v\,(v-\kappa)}\dd v=\frac1{\sqrt{2\pi}}\int_{-\sqrt\alpha}^{\sqrt\alpha}\ee^{\frac12\kappa(\alpha-r^2)}\cosh\bigl(r\sqrt{\tilde\alpha}\,\bigr)\dd r\quad(\alpha>0),
\]
and the left side is $0$ for $\alpha\le0$.
\end{lemma}
\begin{proof}
The Laplace transforms of $\cosh\sqrt{2\tilde\alpha\tau}\,/\sqrt{\pi\tau}$ and $\ee^{\kappa\tau}$ at $v$ are $v^{-1/2}\ee^{\tilde\alpha/2v}$ and $\frac1{v-\kappa}$. The left side is their convolution at $\tau=\frac\alpha2$. Put $\tau=\frac12r^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gamma}]
By reflection let $x_1-x_2=c\sqrt\delta$. We use $v>1$ and $\zeta\in\R$ as coordinates for $t$ and $y$:
\[
 s_1=\delta\,\frac{(v-1)^2}{4v},\qquad s_2=\delta\,\frac{(v+1)^2}{4v},\qquad y=x_1+\frac{c\,s_1}{\sqrt\delta}-2\zeta\sqrt{\frac{s_1s_2}\delta}.
\]
Then $(\sigma_1-\sigma_2)^2=\dfrac{4\delta\zeta^2}{s_1s_2}$ and $\dfrac{A_1}{A_2}=\dfrac{v+1}{v-1}\,\ee^{-2(\ell+\zeta^2)}$. With $\kappa=\tanh(\ell+\zeta^2)$ equation \eqref{JG} becomes
\begin{equation}\label{Gv}
 G=\frac{32\sqrt{pq}}{\delta\sqrt{2\pi}}\int_{-\infty}^\infty\zeta^2\,\sech(\ell+\zeta^2)\,\frac{v^{3/2}}{(v^2-1)(v-\kappa)}\,\exp\Bigl(-\tfrac v2\bigl(\zeta-\tfrac c2\bigr)^2-\tfrac1{2v}\bigl(\zeta+\tfrac c2\bigr)^2\Bigr)\dd\zeta .
\end{equation}
Since $t+\bar v=\frac\delta4(v+\frac1v)$, the claim $G(t)=\int_0^\infty\ee^{-ts}\,2\sqrt{pq}\,\ee^{-\bar vs}\,\Gamma\dd s$ says that $\frac{\delta G}{4\sqrt{pq}}$ is the Laplace transform of $S\mapsto\Gamma$ at $P=\frac12(v+\frac1v)$. As a function of $P$ it is analytic in $\Real P>1$ and $O(|P|^{-3/2})$ on vertical lines, so it is the Laplace transform of its Bromwich integral. There $\dd P=\frac{v^2-1}{2v^2}\dd v$, and Lemma~\ref{lem:bessel} with $\alpha=S-(\zeta-\frac c2)^2$ and $\tilde\alpha=S-(\zeta+\frac c2)^2$ gives
\[
 \frac4{\sqrt{2\pi}}\int\zeta^2\sech(\ell+\zeta^2)\,\frac1{2\pi\ii}\int\frac{\ee^{\frac12\alpha v+\frac12\tilde\alpha/v}}{\sqrt v\,(v-\kappa)}\dd v\dd\zeta=\frac2\pi\int_{-\infty}^\infty\zeta^2\sech(\ell+\zeta^2)\,N(c\zeta;\zeta^2+m,\kappa)\dd\zeta ,
\]
because $\alpha=c\zeta-(\zeta^2+m)$ and $\tilde\alpha=-c\zeta-(\zeta^2+m)$. With $h=\zeta^2$ this is \eqref{Gam}. Finally $q\ee^{-v_1s}+p\ee^{-v_2s}=2\sqrt{pq}\,\ee^{-\bar vs}\cosh(\lambda-S)$ and $\lambda-S=\ell+m$.
\end{proof}

\subsection{Two estimates for the kernel}
In \eqref{Gam} the distance $c$ enters only through $u=c\sqrt h$. We bound the kernel for all $u\ge0$ at once. For $B,C\ge0$ put
\[
 a(B)=\int_0^B\ee^{\frac12\kappa(B^2-x^2)}\dd x,\qquad D(C)=\int_0^T\ee^{-C\tau+\frac12\kappa\tau^2}\dd\tau,\qquad T=\begin{cases}C/\kappa&\kappa>0,\\ \infty&\kappa\le0.\end{cases}
\]

\begin{lemma}\label{lem:osc}
Let $u>|w|$, $B=\sqrt{u-w}$ and $C=\sqrt{u+w}$. Then $N(-u;w,\kappa)=0$ and
\[
 \tfrac12N(u;w,\kappa)=\int_0^T\ee^{-C\tau+\frac12\kappa\tau^2}\sin\bigl(B(C-\kappa\tau)\bigr)\dd\tau+E,\qquad E=\begin{cases}\ee^{-C^2/2\kappa}\,a(B)&\kappa>0,\\0&\kappa\le0.\end{cases}
\]
Hence $\frac12N(u;w,\kappa)\le\min\{a(B),\,D(C)+E\}$.
\end{lemma}
\begin{proof}
We have $\frac12N(u)=\Real\int_0^B\ee^{\Phi(r)}\dd r$ with $\Phi(r)=\frac12\kappa(B^2-r^2)+\ii Cr$. Replace $[0,B]$ by the path $0\to\ii T\to B+\ii T\to B$. On the first side $\ee^\Phi$ is real and $\dd r$ is imaginary. On the third side $\Phi(B+\ii\tau)=-C\tau+\frac12\kappa\tau^2+\ii B(C-\kappa\tau)$, which gives the sine integral. On the second side, for $\kappa>0$ and $T=C/\kappa$, the imaginary part of $\Phi$ vanishes and $\Phi(x+\ii T)=\frac12\kappa(B^2-x^2)-\frac{C^2}{2\kappa}$. For $\kappa\le0$ this side contributes nothing in the limit $T\to\infty$. The bound by $a(B)$ is $\cos\le1$ in \eqref{N}.
\end{proof}

\begin{lemma}\label{lem:zero}
Let $w=-W<0$ and $0\le u\le W$. Then $N(u;w,\kappa)+N(-u;w,\kappa)\le2N(0;w,\kappa)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:bessel} with $\{\alpha,\tilde\alpha\}=\{W+u,W-u\}$ the left side is $\sqrt{2\pi}$ times a contour integral over $\Real v=\sigma$. For $u<W$ we deform the contour to the unit circle and the two sides of $(-\infty,-1]$. The result is
\begin{align*}
 2\sqrt{2\pi}\,\biggl\{&\frac1{2\pi}\int_{-\pi}^\pi\frac{(1-\kappa)\cos\frac\vartheta2}{|\ee^{\ii\vartheta}-\kappa|^2}\,\ee^{W\cos\vartheta}\cos(u\sin\vartheta)\dd\vartheta\\
 &-\frac1\pi\int_1^\infty\frac{\ee^{-\frac12W(\varrho+1/\varrho)}}{\sqrt\varrho\,(\varrho+\kappa)}\cosh\Bigl(\frac u2\bigl(\varrho-\tfrac1\varrho\bigr)\Bigr)\dd\varrho\biggr\}.
\end{align*}
Every other factor is nonnegative, $\cos(u\sin\vartheta)\le1$ and $\cosh\ge1$. So the value is largest at $u=0$. The case $u=W$ follows by continuity.
\end{proof}

For $W\ge0$ let
\[
 \NN(W,\kappa)=N(0;-W,\kappa)=\int_{-\sqrt W}^{\sqrt W}\ee^{\frac12\kappa(W-r^2)+r\sqrt W}\dd r .
\]
For $w\in\R$ define
\begin{equation}\label{n}
 \n(w,\kappa)=\inf_{u_*\ge|w|}\max\Bigl\{\sup_{|w|<u\le u_*}a\bigl(\sqrt{u-w}\,\bigr),\ \sup_{u\ge u_*,\,u>|w|}\bigl(D(\sqrt{u+w}\,)+E\bigr)\Bigr\},
\end{equation}
so that $N(u;w,\kappa)\le2\n(w,\kappa)$ for all $u>|w|$. Let $d_*=\max\Daw=0.54104\ldots$, where $\Daw(x)=\ee^{-x^2}\int_0^x\ee^{y^2}\dd y$. For $\kappa>0$ we have
\begin{equation}\label{DE}
 D(C)=\sqrt{\tfrac2\kappa}\,\Daw\Bigl(\frac C{\sqrt{2\kappa}}\Bigr)\le\sqrt{\tfrac2\kappa}\;d_*,\qquad E\le\sqrt{\frac\pi{2\kappa}}\,\exp\Bigl(-\frac w2\bigl(\kappa+\tfrac1\kappa\bigr)-\frac u2\bigl(\tfrac1\kappa-\kappa\bigr)\Bigr).
\end{equation}
In particular $E\le\sqrt{\pi/2\kappa}\,\ee^{-w/\kappa}$ if $u\ge w\ge0$, and $E\le\sqrt{\pi/2\kappa}\,\ee^{\kappa W}$ if $w=-W<0$ and $u\ge W$. So for $w<0<\kappa$ the number $2\n(w,\kappa)$ may be replaced by
\[
 \bar\n(w,\kappa)=\min\Bigl\{2\n(w,\kappa),\ 2d_*\sqrt{\tfrac2\kappa}+\sqrt{\tfrac{2\pi}\kappa}\,\ee^{\kappa W}\Bigr\}.
\]
In all other cases let $\bar\n=2\n$. Define
\begin{equation}\label{o}
 \ob(w,\kappa)=\begin{cases}\max\{0,\ \bar\n(w,\kappa)-2\NN(W,\kappa)\}&w=-W<0,\\ 2\n(w,\kappa)&w\ge0.\end{cases}
\end{equation}
By Lemmas~\ref{lem:osc} and~\ref{lem:zero}, for all $u\ge0$,
\begin{equation}\label{major}
 N(u;w,\kappa)+N(-u;w,\kappa)\le\ob(w,\kappa)+\begin{cases}2\NN(-w,\kappa)&w<0,\\0&w\ge0.\end{cases}
\end{equation}

\subsection{Two inequalities in two variables}
For $M\ge0$ put
\begin{equation}\label{F0}
 F_0(M,\ell)=\cosh(\ell-M)-\frac2\pi\int_0^M\sqrt h\,\sech(\ell+h)\,\NN(M-h,\tanh(\ell+h))\dd h .
\end{equation}

\begin{lemma}\label{lem:F0}
Let $g(W,y)=2\ee^{-y+W/2}\Bigl(1-\dfrac{\ee^{-\varsigma W/(1+\varsigma)}}{1+\varsigma}\Bigr)$ with $\varsigma=\ee^{-2y}$, and $\beta=\sqrt{M-h}$. Then
\begin{equation}\label{F0f}
 F_0(M,\ell)=\tfrac12\ee^{\ell-M}+\tfrac12\ee^{-\ell-M}(1+2M)+\frac2\pi\int_0^M\sqrt h\int_{-\beta}^{\beta}g(\beta^2-r^2,\ell+h)\,\ee^{\beta r}\dd r\dd h .
\end{equation}
The function $g$ is positive for $W\ge0$, increasing in $W$ and decreasing in $y$.
\end{lemma}
\begin{proof}
We have $\sech(y)\,\ee^{\frac12W\tanh y}=2\ee^{-y+W/2}-g(W,y)$. So \eqref{F0f} follows from
\begin{equation}\label{quarter}
 \frac4\pi\int_0^M\sqrt h\,\ee^{-h}\,\NN(M-h,1)\dd h=\tfrac12\bigl(\ee^M-\ee^{-M}(1+2M)\bigr).
\end{equation}
Here $\NN(M-h,1)=\ee^{M-h}\int_0^{2\sqrt{M-h}}\ee^{-r^2/2}\dd r$. With $h=\xi^2$ and $r=2\eta$ the left side becomes an integral over a quarter disc,
\[
 \frac{16}\pi\,\ee^M\!\!\iint\limits_{\xi,\eta\ge0,\ \xi^2+\eta^2\le M}\!\!\xi^2\,\ee^{-2(\xi^2+\eta^2)}\dd\xi\dd\eta=4\,\ee^M\int_0^{\sqrt M}R^3\ee^{-2R^2}\dd R .
\]
In the definition of $g$ the bracket is positive and increases with $\varsigma$, so $g$ decreases in $y$. Finally $\partial_Wg=\ee^{-y+W/2}-\frac12\tanh(y)\,\sech(y)\,\ee^{\frac12W\tanh y}>0$, because $\frac12\sech y\le\ee^{-y}$.
\end{proof}

\begin{proposition}\label{prop:two}
\textup{(I)} For $m\ge0$ and $\ell\in\R$,
\[
 \frac2\pi\int_0^\infty\sqrt h\,\sech(\ell+h)\,\n\bigl(h+m,\tanh(\ell+h)\bigr)\dd h<\cosh(\ell+m).
\]
\textup{(II)} For $M\ge0$ and $\ell\in\R$,
\[
 \Exc(M,\ell):=\frac1\pi\int_0^\infty\sqrt h\,\sech(\ell+h)\,\ob\bigl(h-M,\tanh(\ell+h)\bigr)\dd h<F_0(M,\ell).
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:line}]
Let $v_1<v_2$. If $m\ge0$, then $w=h+m\ge0$ in \eqref{Gam}, and \eqref{major} with (I) gives $\Gamma<\cosh(\ell+m)$. If $m=-M<0$, then \eqref{major} and \eqref{F0} give $\cosh(\ell+m)-\Gamma\ge F_0(M,\ell)-\Exc(M,\ell)$, which is positive by (II). Hence $f>0$. For $v_1=v_2$ the function $J$ is the pointwise limit of the case $v_2\downarrow v_1$, so it is completely monotone. In both cases $J(t)=\int\ee^{-ts}\mu(\!\dd s)$ with $\mu\ne0$ not concentrated at $0$, because $0<J(t)\le\frac1t$. So the derivatives are strictly alternating. For $0<\vartheta<1$ and $k\ge1$,
\[
 (-1)^kJ^{(k)}(t)=\int s^k\ee^{-ts}\mu(\!\dd s)\le\Bigl(\frac k{\ee\vartheta t}\Bigr)^kJ\bigl((1-\vartheta)t\bigr)\le\Bigl(\frac k{\ee\vartheta t}\Bigr)^k\frac1{(1-\vartheta)t}.
\]
The choice $\vartheta=\frac k{k+1}$ and $k=n-1$ gives \eqref{size}.
\end{proof}

At $c=0$ the kernel is evaluated at $u=0$, and \eqref{Gam} gives $f=2\sqrt{pq}\,\ee^{-\bar vs}F_0(S,\lambda)$. So \eqref{F0f} is a second proof of Theorem~\ref{thm:dim}(a) on the line.

\begin{figure}[t]
\centering
\input{fig_margin.tex}
\caption{Proposition~\ref{prop:two}. The colour is the ratio of the left side to the right side, for (II) with $M=-m$ when $m<0$ and for (I) when $m\ge0$. The proposition says that it is smaller than $1$ everywhere. Inside the outlined region it is bounded by interval evaluation (Proposition~\ref{prop:cert}). Outside it the proof is by hand.}
\label{fig:margin}
\end{figure}

\section{Proof of the two inequalities}\label{sec:proof}

Let $\psi(x)=\sqrt{2/x}\,\Daw(1/\sqrt{2x})$ and $\psi(-x)=\sqrt{\pi/2x}\,\erfcx(1/\sqrt{2x})$ for $x>0$, and $\psi(0)=1$, where $\erfcx(x)=\frac2{\sqrt\pi}\int_0^\infty\ee^{-r^2-2xr}\dd r$. Then
\begin{equation}\label{psi}
 D(C)=\frac1C\,\psi\Bigl(\frac\kappa{C^2}\Bigr),\qquad \psi\le\psi_*=\max_x2x\Daw(x)=1.28475\ldots
\end{equation}
The function $\psi$ increases on $(-\infty,0.2216]$. We write $Y$ for a random variable with density $\frac1\pi\sech y$, and $\E[\,\cdot\,;A]$ for an expectation over the event $A$. In (I) and (II) we may read $\frac1\pi\sech(\ell+h)\dd h$ as the law of $Y=\ell+h$ on $Y>\ell$.

\subsection{Inequality (I) outside the compact region}\label{sec:I}
\subsubsection*{The case $|\ell+m|\ge\frac74$}
Let $m\ge0$. With $u_*=w$ in \eqref{n} we have $C^2\ge2w$, and by \eqref{psi} and \eqref{DE}
\[
 \sqrt h\,\n(w,\kappa)\le\sqrt w\,\n(w,\kappa)\le\frac{\psi_*}{\sqrt2}+\sqrt{\frac\pi2}\,\max_{x>0}\sqrt x\,\ee^{-x}<0.9085+0.5376=1.4461 .
\]
The left side of (I) is at most $2.8922<\cosh\frac74=2.964\ldots$

\subsubsection*{The case $m\ge6$, $|\ell+m|<\frac74$}
Put $\varepsilon=\ell+m$, $k=m-\ell=2m-\varepsilon$, $e=\varepsilon/k$ and $a=-\ell=\frac12(k-\varepsilon)>0$. For $Y=y$ we have $h=y+a$ and $w=y+k>6$. Since $\psi$ is increasing and $D$ is decreasing, $u_*=w$ in \eqref{n} gives
\[
 \sqrt{2w}\,\n(w,\kappa)\le\Psi(y)=\psi\Bigl(\frac{\kappa}{2(y+k)}\Bigr)+1_{y>0}\sqrt{\frac{\pi(y+k)}\kappa}\;\ee^{-(y+k)/\kappa},\qquad\kappa=\tanh y .
\]
Also $\sqrt{2h/w}\le\frac12(1+\frac{2h}w)=\frac32-\frac m{y+k}$. So the left side of (I) is at most
\[
 \E[R(Y);Y>-a],\qquad R(y)=\Bigl(\frac32-\frac m{y+k}\Bigr)\Psi(y).
\]
We pair $y$ with $-y$. For $0<y<a$,
\begin{equation}\label{pair0}
 3-\frac m{k+y}-\frac m{k-y}=3-\frac{1+e}{1-y^2/k^2}\le2-e-(1+e)\frac{y^2}{k^2},
\end{equation}
and for $y\ge a$ the first factor is at most $\frac32\le2-e$.

\emph{If $1\le|\varepsilon|<\frac74$}, then $\Psi\le\psi(\frac1{12})+\sqrt{6\pi}\,\ee^{-6}<1.14$ and the expectation is at most $1.14\,(1-\frac e2)<1.22<\cosh1$.

\emph{If $|\varepsilon|\le1$}, then $k\ge11$, $|e|\le\frac1{11}$ and $a\ge5$. We use
\begin{equation}\label{psi2}
 \psi(-x)\le1-x+3x^2\quad(x\ge0),\qquad\psi(x)\le1+x+5x^2\quad(0\le x\le\tfrac1{22}).
\end{equation}
The first is $\psi(-x)=\int_0^\infty\ee^{-s-xs^2/2}\dd s$ with $\ee^{-b}\le1-b+\frac12b^2$. For the second let $\chi=(\psi-1-x)/x^2$. The differential equation of $\Daw$ becomes $2x^2\chi'=(1-5x)\chi-3$. If $\chi\ge5$ at some point of $(0,\frac1{22}]$, then $\chi$ increases from there on and $\chi(\frac1{22})\ge5$. But $\chi(\frac1{22})=4.1036\ldots$

Insert \eqref{psi2} into $R(y)+R(-y)$ for $0<y<a$. The terms of first order in $\psi$ give
\[
 -\frac{\kappa y}{k^2}\cdot\frac{\frac12-e-\frac32y^2/k^2}{(1-y^2/k^2)^2}\le-\frac{\kappa y}{k^2}\Bigl(\frac12-e-\frac32\frac{y^2}{k^2}\Bigr),
\]
where the bracket is positive for $y<a$. The terms of second order are $\frac{\kappa^2}{4k^2}\bigl[5\,b(\frac yk)+3\,b(-\frac yk)\bigr]$ with $b(\sigma)=\frac32(1+\sigma)^{-2}-\frac12(1+e)(1+\sigma)^{-3}$. For $0\le\sigma\le\frac6{11}$ we have $b(\sigma)\le1.046$ and $b(-\sigma)\le1.05+2.7\sigma$, so they are at most $\frac{\kappa^2}{4k^2}(8.4+8.1\frac yk)$. The exponential term is at most $\frac32\sqrt{\pi k}\,\ee^{-k}$. If these bounds for $R(y)+R(-y)$ are integrated over all $y>0$, the result only increases, because $R\le1.555$ for $y\ge a$ and
\[
 \int_a^\infty\Bigl(1.555-2+e+(1+e)\frac{y^2}{k^2}+\bigl(\tfrac12-e\bigr)\frac{\kappa y}{k^2}\Bigr)\sech y\dd y<0\qquad(k\ge11,\ |\varepsilon|\le1),
\]
as one sees from $\int_a^\infty y^2\ee^{-y}\dd y=(a^2+2a+2)\ee^{-a}$ and $a=\frac12(k-\varepsilon)$. With
\[
 \int_0^\infty\bigl(1,\,y^2,\,\kappa y,\,\kappa y^3,\,\kappa^2,\,\kappa^2y\bigr)\frac{\sech y}\pi\dd y=\Bigl(\frac12,\ \frac{\pi^2}8,\ \frac12,\ \frac{3\pi^2}8,\ \frac14,\ 0.4507\ldots\Bigr)
\]
we obtain that the left side of (I) is at most
\[
 1-\frac e2+\frac1{k^2}\Bigl[-\frac{(1+e)\pi^2}8-\frac{1-2e}4+0.525+\frac{0.913}k+\frac{5.56}{k^2}+0.02\Bigr].
\]
Since $\cosh\varepsilon\ge1+\frac12\varepsilon^2$ and $\frac12k^2\varepsilon^2+\frac12k\varepsilon\ge-\frac18$, the right side of (I) exceeds this by at least
\[
 \frac1{k^2}\Bigl[-\frac18+\frac{\pi^2}8+\frac14-0.525-\frac1{11}\Bigl(\frac{\pi^2}8-\frac12\Bigr)-0.083-0.046-0.02\Bigr]>\frac{0.6}{k^2}>0 .
\]

\subsection{The size of $\ob$}\label{sec:o}
\begin{lemma}\label{lem:o}
Let $W>0$ and $-1<\kappa<1$.
\begin{enumerate}[label=(\alph*),nosep]
\item $\ob(-W,\kappa)=0$ if $W\ge1$ and $\kappa\le0$, and also if $W\ge2$ and $0<\kappa\le\max\{\frac2{\pi W},\frac4{25}\}$.
\item If $0<\kappa$ and $\kappa W\ge\frac2\pi$, then $\ob(-W,\kappa)\le2d_*\sqrt{\frac2\kappa}+\dfrac{2\ee^{-W}}{\sqrt W(1+\kappa)}$.
\item $\ob\le4$ on $\R\times(-1,1)$, and $\ob(-W,\kappa)\le1.63$ if $W\ge2$ and $\kappa\ge\tanh1$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(a), $\kappa\le0$.} Take $u_*=\sqrt{1+W^2}$ in \eqref{n}. Since $a(B)\le B$, $D(C)\le\frac1C$ and $E=0$, we get $\n\le(\sqrt{1+W^2}+W)^{1/2}$. On the other side $\NN(W,\kappa)\ge\NN(W,-1)=\sqrt2\,\ee^W\Daw(\sqrt{2W})=:\nu(W)$. At $W=1$ the two numbers are $1.5538$ and $1.7396$. For $W\ge1$ the logarithmic derivative of $\nu$ is $\frac1{x\Daw(x)}-1\ge\frac2{\psi_*}-1>0.55$ with $x=\sqrt{2W}$, and that of the other side is $\frac1{2\sqrt{1+W^2}}\le0.36$.

\emph{(a), $W\ge2$ and $0<\kappa\le\frac2{\pi W}$.} Take $u_*=W+\frac12$. Then $\frac12\kappa B^2\le\frac2\pi+\frac1{4\pi}$ gives $a(B)\le1.65\sqrt{2W+\frac12}$, and \eqref{psi}, \eqref{DE} give $D+E\le\sqrt2\,\psi_*+\ee^{2/\pi}\sqrt{\pi/2\kappa}\;\ee^{-\frac14(1/\kappa-\kappa)}\le3.9$. Both are smaller than $\NN(W,0)=2\sinh(W)/\sqrt W\le\NN(W,\kappa)$, which is $5.12\ldots$ at $W=2$.

\emph{(b).} Completing the square gives
\begin{equation}\label{NNerf}
 \NN(W,\kappa)=\sqrt{\frac\pi{2\kappa}}\;\ee^{\kappa W}\,\ee^{a_1a_2}\bigl(\erf a_2-\erf a_1\bigr),\qquad a_1=\frac{\sqrt W(1-\kappa)}{\sqrt{2\kappa}},\quad a_2=\frac{\sqrt W(1+\kappa)}{\sqrt{2\kappa}},
\end{equation}
and $\ee^{a_1a_2}(\erf a_2-\erf a_1)=\ee^{W(1-\kappa)}\erfcx(a_1)-\ee^{-W(1+\kappa)}\erfcx(a_2)$. The function $\erfcx$ is a Laplace transform of a positive function, hence log-convex, and $\erfcx(a)\ge\ee^{-2a/\sqrt\pi}$. Moreover $\erfcx(a)\le\frac1{\sqrt\pi\,a}$. Therefore
\begin{equation}\label{osharp}
 \ob(-W,\kappa)\le2d_*\sqrt{\tfrac2\kappa}+\sqrt{\tfrac{2\pi}\kappa}\,\ee^{\kappa W}\Bigl[1-\ee^{W(1-\kappa)\bigl(1-\sqrt{2/(\pi\kappa W)}\bigr)}\Bigr]+\frac{2\ee^{-W}}{\sqrt W(1+\kappa)} ,
\end{equation}
and the bracket is at most $0$ when $\kappa W\ge\frac2\pi$.

\emph{(a), $W\ge2$ and $\frac2{\pi W}<\kappa\le\frac4{25}$.} Then $W\ge3.97$. For all $u>W$ we have $D+E\le\kappa^{-1/2}(\sqrt2\,d_*+\sqrt{\pi/2}\,\ee^{\kappa W})\le\sqrt{\pi W/2}\,(0.77+1.26\,\ee^{0.16W})$, which is smaller than $2\sinh(W)/\sqrt W$.

\emph{(c).} For $W\ge2$ the bound $4$ follows from (a) and (b), since $2d_*\sqrt{2/\kappa}\le3.83$ for $\kappa\ge\frac4{25}$. For $w\ge\frac75$ take $u_*=w$. Then $\ob=2\n\le2\bigl(\psi_*/\sqrt{2w}+\sqrt{\pi/2}\,\ee^{-w}\bigr)<2.2$. For $-2\le w\le\frac75$ the bound is part of Proposition~\ref{prop:cert}. Now let $W\ge2$ and $\kappa\ge\tanh1$, and put $\tau=1-\kappa\le0.2385$. Then $\kappa W\ge1.523$ and $1-\sqrt{2/(\pi\kappa W)}\ge0.353$. In \eqref{osharp} use $1-\ee^b\le-b$ and $\kappa^{-1/2}\le1+0.62\tau$. This gives $\ob\le\sqrt2\,\bigl[(1+0.62\tau)\,1.0821-5.7\,\tau\bigr]+0.0957\,(1+\tau)\le1.63$.
\end{proof}

\subsection{Inequality (II) outside the compact region}\label{sec:II}
\subsubsection*{The case $M\ge6$}
Let $\ell\ge0$ and $X=\ee^{2\ell-M}$. From $\ee^{-b}\le\frac1{1+b}$ we get $g(W,y)\ge2\ee^{-y+W/2}\,\frac{\varsigma(1+W)}{1+\varsigma(1+W)}$. Put $r=\beta-\rho$ in \eqref{F0f}. Then $\frac12W+\beta r=\beta^2-\frac12\rho^2$ and $1+W=1+2\beta\rho-\rho^2\le1+M$. Since
\[
 \int_0^{2\beta}\ee^{-\rho^2/2}(1+2\beta\rho-\rho^2)\dd\rho=2\beta ,
\]
the double integral in \eqref{F0f} gives
\begin{equation}\label{F0low}
 \ee^\ell F_0(M,\ell)\ge\frac X2+\frac{\frac8\pi\int_0^M\sqrt{h(M-h)}\,\ee^{-4h}\dd h}{X+(1+M)\ee^{-M}}\ge\frac X2+\frac{0.269\sqrt{M-1}}{X+(1+M)\ee^{-M}} .
\end{equation}

\emph{If $\ell\ge1$}, the inequality between the arithmetic and the geometric mean gives $\ee^\ell F_0\ge\sqrt{0.538\sqrt5}-0.009>1.087$. For $h\le M-2$ we have $M-h\ge2$ and $\tanh(\ell+h)\ge\tanh1$, so Lemma~\ref{lem:o}(c) gives
\[
 \ee^\ell\Exc\le\frac2\pi\Bigl(1.63\,\Gamma\bigl(\tfrac32\bigr)+2.37\int_4^\infty\sqrt h\,\ee^{-h}\dd h\Bigr)<0.99 .
\]
\emph{If $0\le\ell<1$}, then $\ee^\ell\Exc\le\frac8\pi\Gamma(\frac32)<2.26$. The last term of \eqref{F0low} is at least $\frac{0.269\sqrt{M-1}\,\ee^M}{\ee^2+1+M}>16$.

\emph{If $\ell<0$}, put $L=-\ell$. The double integral in \eqref{F0f} decreases in $\ell$, and \eqref{F0low} at $\ell=0$ gives
\[
 F_0\ge\tfrac12\ee^{L-M}(1+2M)+\frac{0.269\sqrt{M-1}\,\ee^M}{M+2} .
\]
By Jensen's inequality $\Exc\le4\,\E\bigl[\sqrt{Y+L};Y>-L\bigr]\le4\sqrt{L+\frac2\pi}$. For $L\le M+1$ the last term of $F_0$ is larger than this, for $L\ge M+1$ the first term is. At $M=6$, $L=7$ the three numbers are $30.3$, $17.6$ and $11.1$.

\subsubsection*{The case $M\le6$}
\emph{If $\ell\ge\frac M2+\frac45$}, then $F_0\ge\frac12\ee^{\ell-M}$ and $\Exc\le\frac8\pi\Gamma(\frac32)\ee^{-\ell}<2.26\,\ee^{-\ell}$, while $\frac12\ee^{2\ell-M}\ge\frac12\ee^{8/5}>2.47$.

\emph{If $\ell=-L\le-3$}, use $g(W,y)\ge2\ee^{-y+W/2}\,\frac\varsigma{1+\varsigma}\ge2\ee^{-y+W/2}(1-\ee^{2y})$ in \eqref{F0f}, then \eqref{quarter} for the first part and $\NN(M-h,1)\le\sqrt{\pi/2}\,\ee^{M-h}$ for the second. This gives
\[
 F_0\ge\tfrac12\ee^{M+L}-1.07\,M^{3/2}\ee^{M-L}\ge0.46\,\ee^L .
\]
As before $\Exc\le4\sqrt{L+\frac2\pi\ee^{-L}}$, which is smaller for $L\ge3$. At $L=3$ the numbers are $9.2$ and $7.0$.

\subsection{The compact region}\label{sec:compact}
\begin{proposition}\label{prop:cert}
Inequality \textup{(I)} holds for $0\le m\le6$, $|\ell+m|\le\frac74$. Inequality \textup{(II)} holds for $0\le M\le6$, $-3\le\ell\le\frac M2+\frac45$. Moreover $\ob(w,\kappa)\le3.9$ for $-2\le w\le\frac75$ and $-1<\kappa<1$.
\end{proposition}
\begin{proof}
The program \texttt{certificate.py} evaluates both inequalities on cells of the $(m,\ell)$ plane. On each cell of the variables $w$ and $y=\ell+h$ the functions $\n$, $\ob$, $\sech$ and $g$ are replaced by extreme values that follow from the monotonicity of their ingredients (Appendix~\ref{app:cert}). Table~\ref{tab:cert} lists the margins.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllr@{}}
\toprule
Region & Cell & Certified bound & Attained near $(m,\ell+m)$ or $(M,\ell)$\\
\midrule
(I), $0\le m\le1$ & $1/64$ & $\cosh(\ell+m)-\text{left side}\ge0.0951$ & $(0.00,-0.34)$\\
(I), $1\le m\le2$ & $1/64$ & \phantom{$\cosh(\ell+m)-\text{left side}$}$\;\ge0.0606$ & $(1.98,-0.19)$\\
(I), $2\le m\le3$ & $1/128$ & \phantom{$\cosh(\ell+m)-\text{left side}$}$\;\ge0.0378$ & $(2.99,-0.12)$\\
(I), $3\le m\le5$ & $1/256$ & \phantom{$\cosh(\ell+m)-\text{left side}$}$\;\ge0.0133$ & $(5.00,-0.06)$\\
(I), $5\le m\le6$ & $1/512$ & \phantom{$\cosh(\ell+m)-\text{left side}$}$\;\ge0.0092$ & $(6.00,-0.05)$\\
(II), $0\le M\le3$ & $1/64$ & $\Exc/F_0\le0.952$ & $(0.44,-0.06)$\\
(II), $3\le M\le6$ & $1/64$ & \phantom{$\Exc/F_0$}$\;\le0.727$ & $(3.00,1.53)$\\
$-2\le w\le\frac75$ & $1/64$ & $\ob\le3.89$ & \\
\bottomrule
\end{tabular}
\caption{The certificate for the compact region. The computation takes $40$ seconds.}
\label{tab:cert}
\end{table}

Sections~\ref{sec:I}, \ref{sec:II} and~\ref{sec:compact} together prove Proposition~\ref{prop:two}, and with it Theorem~\ref{thm:line}.

\section{A third Gaussian}\label{sec:third}

By the reductions in Section~\ref{sec:prelim} let $v_1=0$ and $v_2=1$. For $L\ge1$ put $V=\ee^L$, $w_L=L^{-1/2}\ee^{-L/2}$ and
\[
 P=q\,\varphi_t+p\,\varphi_{t+1}+w_L\,\varphi_{t+V}.
\]
This is $1+w_L$ times the density of a law as in Theorem~\ref{thm:third} with $w=\frac{w_L}{1+w_L}\to0$. We show that for all large $L$ its Fisher information is not completely monotone. In the variable $\omega=y^2/2t$,
\begin{equation}\label{Jom}
 J(t)=\frac2{1+w_L}\sqrt{\frac2t}\int_0^\infty\sqrt\omega\,\frac{(\partial_\omega P)^2}P\dd\omega,\qquad P=\frac{\ee^{-\omega}}{\sqrt{2\pi t}}\,Q(\omega,t),
\end{equation}
\[
 Q=q+p\sqrt{\frac t{t+1}}\,\ee^{\omega/(t+1)}+w_L\sqrt{\frac t{t+V}}\,\ee^{\omega V/(t+V)} .
\]
The interesting times are of order $L$. For $t=L\theta$ with $\theta$ in a compact subset of $\Real\theta>0$,
\begin{equation}\label{Qlim}
 Q=q+p\,\ee^{\omega/(L\theta)}+\sqrt\theta\,\ee^{\omega-L}+O\Bigl(\frac1L\Bigr)\qquad\text{uniformly for }0\le\omega\le L+O(1).
\end{equation}

\begin{lemma}\label{lem:nozero}
Let $K\subset\{\Real\theta>0\}$ be compact. Suppose that for all $\theta\in K$
\begin{enumerate}[label=(\roman*),nosep]
\item $q+p\,\ee^{x/\theta}\ne0$ for $0\le x\le1$, and
\item $F(\theta):=-\theta^{-1/2}(q+p\,\ee^{1/\theta})\notin(0,\infty)$.
\end{enumerate}
Then for all large $L$ the function $Q(\,\cdot\,,L\theta)$ has no zero on $[0,\infty)$ for any $\theta\in K$.
\end{lemma}
\begin{proof}
Suppose $Q(\omega_L,L\theta_L)=0$ for a sequence $L\to\infty$ with $\theta_L\to\theta\in K$. If $\omega_L-L\to\infty$, the third term of $Q$ has modulus at least $c\,\ee^{(\omega_L-L)/2}$ and exceeds the other two, which are at most $C\ee^{C\omega_L/L}$. If $\omega_L-L\to y\in\R$, then \eqref{Qlim} gives $q+p\ee^{1/\theta}+\sqrt\theta\,\ee^y=0$, against (ii). If $\omega_L-L\to-\infty$ and $\omega_L/L\to x\in[0,1]$, then $q+p\ee^{x/\theta}=0$, against (i).
\end{proof}

\begin{figure}[t]
\centering
\input{fig_third.tex}
\caption{The proof of Theorem~\ref{thm:third} for $q/p=\ee^2$. Left: the plane of $\theta=t/L$. For large $L$ a zero of the density lies on the integration path $\omega>0$ only when $\theta$ is on one of the two curves that meet at $\theta_*$. Right: the two zeros that cross the path when $\theta$ enters the arc $C_1$ at $\chi_A$ or at $\chi_B$, drawn for $L=60$. The zero $\omega_A$ comes from the two main Gaussians, the zero $\omega_B$ from the third.}
\label{fig:third}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:third}]
Let
\[
 \theta_*=\frac1{\log(q/p)+\ii\pi},\qquad \phi=-\arg\theta_*\in\bigl(0,\tfrac\pi2\bigr).
\]
Here $\Real\theta_*>0$ because $q>p$. We study the circle $\theta=\theta_*(1+\rho\,\ee^{\ii\chi})$ with a small fixed $\rho$.

\emph{Exceptional points.} Condition (i) fails at $\theta$ if and only if $\theta=x/(\log\frac qp+(2j+1)\ii\pi)$ with $0<x\le1$ and $j\in\mathbb Z$. On the circle this happens only for $j=0$, $x=1-\rho$, that is at $\chi_A=\pi$. The function $F$ has a simple zero at $\theta_*$ with $F'(\theta_*)=-q\,\theta_*^{-5/2}$, so
\[
 F(\theta)=-q\,\theta_*^{-3/2}\rho\,\ee^{\ii\chi}\bigl(1+O(\rho)\bigr).
\]
For small $\rho$ condition (ii) fails at exactly one point $\chi_B=\pi-\frac32\phi+O(\rho)$ of the circle. Since $0<\phi<\frac\pi2$, we have $0<\chi_B<\chi_A$. Let $C_1$ be the open arc $\chi_B<\chi<\chi_A$ and $C_0$ the rest of the circle without $\chi_A,\chi_B$. Then $\chi=0$ belongs to $C_0$.

\emph{Connection to the real axis.} For $\theta=\theta_*/\tau$ with $0<\tau<1$ we have $\ee^{1/\theta}=(\frac qp)^\tau\ee^{\ii\pi\tau}$. The number $q+p(\frac qp)^\tau\ee^{\ii\pi\tau}$ has positive real and imaginary part, so its argument is in $(0,\frac\pi2)$, and $\arg\theta^{-1/2}=\frac\phi2<\frac\pi4$. Hence (ii) holds, and (i) holds because $\Imag\frac x\theta\in[0,\pi)$. For small $\tau$ the point $\theta$ can be rotated to the positive axis with (i) and (ii) intact. By Lemma~\ref{lem:nozero}, for large $L$ the integral in \eqref{Jom} continues $J$ analytically from the positive axis to $L\theta$ for $\theta$ in every compact part of $C_0$.

\emph{Two continuations.} Suppose that $J$ is completely monotone for arbitrarily large $L$. Then $J$ is analytic in $\Real t>0$, in particular near the circle. When $\theta$ passes $\chi_A$ from $C_0$ to $C_1$, exactly one zero $\omega_A$ of $Q$ crosses the positive axis. By \eqref{Qlim} it is $\omega_A=L\theta/\theta_*+O(1)$, and the crossing is transversal. When $\theta$ passes $\chi_B$ from $C_0$ to $C_1$, exactly one zero $\omega_B=L+\log F(\theta)+o(1)$ crosses, with the branch of the logarithm that is real at $\chi_B$. Denote by $I(t)$ the right side of \eqref{Jom} for $\theta\in C_1$. At a simple zero $\omega$ of $P$ the residue of $\sqrt\omega\,(\partial_\omega P)^2/P$ is $\sqrt\omega\,\partial_\omega P$. The residue theorem gives on $C_1$
\[
 J-I=\pm\frac{4\pi\ii}{1+w_L}\sqrt{\frac2t}\,\sqrt{\omega_A}\,\partial_\omega P(\omega_A)\qquad\text{and}\qquad J-I=\pm\frac{4\pi\ii}{1+w_L}\sqrt{\frac2t}\,\sqrt{\omega_B}\,\partial_\omega P(\omega_B),
\]
so $|\sqrt{\omega_A}\,\partial_\omega P(\omega_A)|=|\sqrt{\omega_B}\,\partial_\omega P(\omega_B)|$ for all $\theta\in C_1$.

\emph{Comparison.} At a zero, $\partial_\omega P=(2\pi t)^{-1/2}\ee^{-\omega}\,\partial_\omega Q$. Fix $\theta\in C_1$ close to $\chi_A$ with $\Real\frac\theta{\theta_*}=1-\rho_1$, $\rho_1>0$. At $\omega_A$ we have $p\,\ee^{\omega_A/(L\theta)}\to-q$ and the third term of $Q$ is exponentially small, so
\[
 |\partial_\omega Q(\omega_A)|=\frac{q}{L|\theta|}(1+o(1)),\qquad |\ee^{-\omega_A}|\ge c\,\ee^{-(1-\rho_1)L}.
\]
At $\omega_B$ we have $|\partial_\omega Q(\omega_B)|\le C$ and $|\ee^{-\omega_B}|\le C\,\ee^{-L}$. The ratio of the two residues is at least $c\,\ee^{\rho_1L}/L$, which contradicts their equality for large $L$.
\end{proof}

\begin{proposition}\label{prop:forty}
Let $X$ be the mixture of $N(0,1)$, $N(0,2)$ and $N(0,100)$ with weights $1-10^{-4}-10^{-8}$, $10^{-4}$ and $10^{-8}$. Then
\[
 (-1)^{39}J^{(39)}\bigl(\tfrac3{10}\bigr)=-1.7839592\ldots\cdot10^{41}<0 .
\]
So $h^{(40)}(\frac3{10})>0$, while \eqref{CM} requires $h^{(40)}\le0$.
\end{proposition}
\begin{proof}
Ball arithmetic, program \texttt{examples.py} (Appendix~\ref{app:ex}).
\end{proof}

In the scale of the Gaussian $N(0,1)$ this is $\frac{(1.3)^{40}}{39!}(-1)^{39}J^{(39)}(\frac3{10})=-0.31588\ldots$, while a single Gaussian gives $1$. The size grows quickly with the order: at $n=61$ the same number is $-1.3\cdot10^5$.

\section{An open question}\label{sec:open}

\begin{question}
Which probability measures $\nu$ on $(0,\infty)$ have the property that the scale mixture $\int N(0,v)\,\nu(\!\dd v)$ on the line has completely monotone Fisher information along the heat flow?
\end{question}

Every $\nu$ with two atoms has it by Theorem~\ref{thm:line}. If the smaller atom has the larger weight, then by Theorem~\ref{thm:third} every weak neighbourhood of $\nu$ contains measures with three atoms that do not have it.

\appendix
\section{The cells of Proposition~\ref{prop:cert}}\label{app:cert}

Fix a cell size $\varepsilon$ and let $w\in[w_0,w_1]$ and $y\in[y_0,y_1]$ be intervals of length $\varepsilon$ with ends in $\varepsilon\mathbb Z$. Put $\kappa_i=\tanh y_i$. Then $\kappa_0\ge0$ or $\kappa_1\le0$.

\subsection*{Bounds for $\n$}
Let $A(\tau)=\int_0^1\ee^{\tau(1-x^2)}\dd x$, which is increasing and equals $\Daw(\sqrt{-\tau})/\sqrt{-\tau}$ for $\tau<0$. For $u_*\ge\max|w|$ on the cell put $B_*^2=u_*-w_0$ and $C_*^2=u_*+w_0$.
\begin{itemize}[nosep]
\item $a(B)\le B_*A(\frac12\kappa_1B_*^2)$ for $B\le B_*$ if $\kappa_1B_*^2\ge-1.706$. Otherwise $a(B)\le\sqrt{2/|\kappa_1|}\,d_*$.
\item $D(C)\le\frac1{C_*}\psi(\kappa_1/C_*^2)$ for $C\ge C_*$ if $\kappa_1\le0$. If $\kappa_0\ge0$, then $D(C)\le\frac1{C_*}\sup_{x\le\kappa_1/C_*^2}\psi(x)$ and $D(C)\le\sqrt{2/\kappa_0}\,d_*$.
\item $E=\sqrt{\frac\pi{2\kappa}}\,\exp\bigl(-\frac{C^2}{2\kappa}+\frac{\kappa B^2}2\bigr)\erf\bigl(B\sqrt{\kappa/2}\bigr)$. The exponent decreases in $u$ and $w$ and increases in $\kappa$. The half-line $u\ge u_*$ is divided at $u_*+0.25,0.5,0.8,1.2,1.7,2.4,3.3,4.5,6.5,10$. On each piece the exponent is evaluated at the left end and the error function at the right end. If $\kappa_0=0$, then $\kappa^{-1/2}\ee^{-C^2/2\kappa}$ is increasing for $\kappa<C^2$.
\end{itemize}
The program takes the minimum over $21$ values of $u_*$, and over $u_*=w$ if $w_0>\frac15$. For large $w_0$ it uses $u_*=w$ only.

\subsection*{Bounds for $\ob$}
For $w=-W$ and $W\in[W_0,W_1]$ we have $\NN(W,\kappa)\ge\ee^{-(W_1-W_0)}\NN(W_0,\kappa_0)$, because the exponent $W(\frac12\kappa(1-x^2)+x)$ changes by at least $-(W-W_0)$ for $|x|\le1$. For the second term in $\bar\n$ the difference $\sqrt{2\pi/\kappa}\,\ee^{\kappa W}-2\NN(W,\kappa)$ equals $\sqrt{2\pi/\kappa}\,\ee^{\kappa W}\bigl[1-\ee^{a_1a_2}(\erf a_2-\erf a_1)\bigr]$ by \eqref{NNerf}. Here $a_1a_2=\frac W2(\frac1\kappa-\kappa)$, and $a_1/\sqrt W$, $a_2/\sqrt W$ decrease in $\kappa$.

\subsection*{Integrals}
Let $m\in[a,a+1]\varepsilon$ and $\ell\in[b,b+1]\varepsilon$ with integers $a,b$. If $h\in[k,k+1]\varepsilon$, then $w$ and $y$ lie in two adjacent cells each. The maximum of the four values of $\sech(y)\,\n$ is multiplied by $\int_{k\varepsilon}^{(k+1)\varepsilon}\sqrt h\dd h$. For $y\ge15$ the bounds $\sqrt h\,\n\le1.4461$ and $\ob\le4$ are used. In \eqref{F0f} the inner integral increases in $\beta$ and decreases in $y$ by Lemma~\ref{lem:F0}. It is evaluated at one corner of the cell by Gauss--Legendre quadrature with $40$ nodes, whose error for this entire integrand is below $10^{-30}$.

The one-dimensional functions $\psi$, $A$, $\erf$ and $\Daw$ enter through tables of upper and lower bounds computed with the library Arb \cite{Arb}. All sums have positive terms, and a relative slack of $10^{-9}$ is added at every step to cover the rounding of double precision.

\section{The two explicit laws}\label{app:ex}

Let $f$ be analytic in the strip $|\Imag v|<b$ with $\int|f(v+\ii v')|\dd v\le M$ for $|v'|<b$. The trapezoidal sum with step $\Delta$ satisfies \cite[Thm.~5.1]{TW}
\[
 \Bigl|\int_{-\infty}^\infty f-\Delta\sum_{j\in\mathbb Z}f(j\Delta)\Bigr|\le\frac{2M}{\ee^{2\pi b/\Delta}-1}.
\]
If this holds for $t=t_0(1-u)$ with $|u|\le\varrho$, Cauchy's estimate bounds the error of the $k$-th Taylor coefficient at $t_0$ by $\varrho^{-k}$ times the same number. For Proposition~\ref{prop:twenty} the integral is \eqref{single} in the variable $v=\log(z(t+1))$, with $b=\frac14$, $\varrho=\frac1{50}$ and $\Delta=\frac1{100}$. For Proposition~\ref{prop:forty} it is $\int P_y^2/P\dd y$ with $b=0.15$, $\varrho=0.12$, $\Delta=0.0058$ and $31\,896$ nodes. In both cases the program verifies on cells that the denominator has no zero in the strip for $|u|\le\varrho$ and computes $M$. For the second law it finds $|P|\ge0.43$ times the sum of the moduli of the three Gaussians.


\begin{thebibliography}{99}\small\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{CG}
F.~Cheng and Y.~Geng, \emph{Higher order derivatives in Costa's entropy power inequality}, IEEE Trans. Inform. Theory \textbf{61} (2015), 5892--5905.

\bibitem{Costa}
M.~H.~M.~Costa, \emph{A new entropy power inequality}, IEEE Trans. Inform. Theory \textbf{31} (1985), 751--760.

\bibitem{E}
E.~Ercan, \emph{McKean's entropy conjecture fails at every order beyond the second}, preprint (2026).

\bibitem{Ful}
A.~Fulgaud, \emph{Fisher information need not be convex along the heat flow}, research draft (2026), \href{https://github.com/FulgaudAlaix/Fisher-Information-Convexity-and-Entropy-Power-Interpolation}{github.com/FulgaudAlaix}.

\bibitem{GS}
Y.~Gu and M.~Sellke, \emph{A counterexample to the Gaussian completely monotone conjecture}, \href{https://arxiv.org/abs/2605.11656}{arXiv:2605.11656} (2026).

\bibitem{GYG}
L.~Guo, C.-M.~Yuan and X.-S.~Gao, \emph{Lower bounds on multivariate higher order derivatives of differential entropy}, Entropy \textbf{24} (2022), 1155. \href{https://doi.org/10.3390/e24081155}{doi:10.3390/e24081155}.

\bibitem{Arb}
F.~Johansson, \emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic}, IEEE Trans. Comput. \textbf{66} (2017), 1281--1292.

\bibitem{Kit}
K.~Kitamura, \emph{A 41-dimensional counterexample to convexity of Fisher information along the heat flow}, repository with formal proof (2026), \href{https://github.com/KitaKen1/fisher-information-nonconvexity}{github.com/KitaKen1/fisher-information-nonconvexity}.

\bibitem{McKean}
H.~P.~McKean, \emph{Speed of approach to equilibrium for Kac's caricature of a Maxwellian gas}, Arch. Rational Mech. Anal. \textbf{21} (1966), 343--367.

\bibitem{SSV}
R.~L.~Schilling, R.~Song and Z.~Vondra\v{c}ek, \emph{Bernstein Functions: Theory and Applications}, 2nd ed., De Gruyter, 2012.

\bibitem{TW}
L.~N.~Trefethen and J.~A.~C.~Weideman, \emph{The exponentially convergent trapezoidal rule}, SIAM Rev. \textbf{56} (2014), 385--458.

\bibitem{WangOtto}
G.~Wang, \emph{A higher-order Otto calculus approach to the Gaussian completely monotone conjecture}, \href{https://arxiv.org/abs/2408.13957}{arXiv:2408.13957} (2024).

\bibitem{Widder}
D.~V.~Widder, \emph{The Laplace Transform}, Princeton Univ. Press, 1941.

\bibitem{ZFGWhex}
J.~Zou, L.~Fan, J.~Gao and J.~Wang, \emph{A hexagonal counterexample to log-convexity of Fisher information along the heat flow}, \href{https://arxiv.org/abs/2605.18081}{arXiv:2605.18081} (2026).

\bibitem{ZFGWlog}
J.~Zou, L.~Fan, J.~Gao and J.~Wang, \emph{An explicit family of log-concave counterexamples to the Gaussian completely monotone conjecture}, \href{https://arxiv.org/abs/2608.30275}{arXiv:2608.30275} (2026).
\end{thebibliography}
\end{document}